\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\newcommand{\F}{\mathbb{F}}

\begin{document}
\title{Which numbers $1/(qp^2)$ and $1/(qp^3)$ are Chermak--Delgado ratios?}
\hypersetup{pdftitle={Which numbers 1/(qp\textasciicircum 2) and 1/(qp\textasciicircum 3) are Chermak-Delgado ratios?},pdfauthor={Responsible person: Yufeng Liu}}
\author{Responsible person: Yufeng Liu\\
Hokkaido University\\
ORCID 0009-0006-8032-7848\\
\small (Primarily AI-generated text; no human author claimed)}
\date{Version 1, 28 December 2026}
\maketitle
\begin{abstract}
For a finite group $G$ let $f(G)=m(G)/|G|^2$, where $m(G)$ is the maximum of $|H||C_G(H)|$ over all subgroups $H$ of $G$. T\u{a}rn\u{a}uceanu asked for which positive integers $d$ there is a finite group with $f(G)=1/d$. It is known that every $d$ whose prime exponents are all at least $2$ occurs, and that no squarefree $d>1$ occurs. We settle the first mixed cases. Let $p\ne q$ be primes. Then $1/(qp^2)$ is a value of $f$ if and only if $q$ divides $p^2-1$, and $1/(qp^3)$ is a value of $f$ if and only if $q=2$, or $(p,q)=(2,3)$, or $q=3$ and $p\equiv1\pmod3$. The proofs are elementary and the groups are explicit. The results are formalized in Lean~4.
\end{abstract}

\section{Introduction}
The \emph{Chermak--Delgado measure} \cite{cd} of a subgroup $H$ of a finite group $G$ is $m_G(H)=|H||C_G(H)|$, and $m(G)$ is its maximum over all subgroups. T\u{a}rn\u{a}uceanu \cite{ta} studies the function
\[f(G)=\frac{m(G)}{|G|^2}\in(0,1],\]
which is $1$ exactly for abelian groups. That paper proves that $f(G)=1/d$ has a solution $G$ if every prime divides $d$ with exponent $0$ or at least $2$, and that it has none if $d>1$ is squarefree \cite[Theorem~1.2]{ta}. It observes that $f(S_4)=1/24$, so that some mixed values occur, and poses the following problem.

\medskip\noindent\textbf{Open problem} \cite{ta}. \emph{Determine all positive integers $d$ such that there is a finite group $G$ with $f(G)=1/d$.}
\medskip

We answer this for the two smallest mixed exponent patterns.

\begin{theorem}\label{thm:main}
Let $p\neq q$ be primes.
\begin{enumerate}
\item[(a)] There is a finite group $G$ with $f(G)=1/(qp^2)$ if and only if $q$ divides $p^2-1$.
\item[(b)] There is a finite group $G$ with $f(G)=1/(qp^3)$ if and only if one of the following holds: $q=2$; or $q=3$ and $p=2$; or $q=3$ and $p\equiv1\pmod3$.
\end{enumerate}
\end{theorem}

For example, $1/12$, $1/18$, and $1/24$ are values of $f$, but $1/20$, $1/40$, and $1/56$ are not. In (a), a given $p$ allows only the primes $q$ dividing $p-1$ or $p+1$. In (b), only $q=2$ and $q=3$ are possible.

In the groups that we construct, the only prime divisors of the order are $p$ and $q$. Since $f(G_1\times G_2)=f(G_1)f(G_2)$, products of these groups with each other and with the groups of \cite{ta} give more values, for instance $1/450$ from $450=(2\cdot3^2)\cdot5^2$.

We found no earlier solution of these cases.

\section{Reduction to the central quotient}
Let $G$ be a finite group, $Z=Z(G)$, and $Q=G/Z$. For $u,v\in Q$ let $[u,v]\in G$ be the commutator of lifts of $u$ and $v$. It does not depend on the lifts. For $u\in Q$ put
\[K_u=\{v\in Q:[u,v]=1\}.\]
This is $C_G(x)/Z$ for a lift $x$ of $u$, so it is a subgroup and $u\in K_u$. If $u$ and $v$ commute in $Q$, then $[u,v]\in Z$, conjugation does not change it, and $[u,vv']=[u,v][u,v']$ whenever $v'$ also commutes with $u$. If $K_u=Q$, then $u=1$.

\begin{lemma}\label{lem:red}
Let $p\ne q$ be primes, $d=qp^2$ or $d=qp^3$, and $f(G)=1/d$. Then $|Q|=d$, and
\begin{equation}\label{eq:cd}
|B|^2\le d\quad\text{for every subgroup $B\le Q$ such that $[u,v]=1$ for all $u,v\in B$.}
\end{equation}
In particular, the order of every element of $Q$ is at most $\sqrt d$.
\end{lemma}
\begin{proof}
Let $M$ and $L$ be the largest and the smallest subgroup in the Chermak--Delgado lattice of $G$. Then $L=C_G(M)\le M$, and \cite[(2)]{ta}
\[f(G)=\frac1{[G:L][G:M]},\qquad f(G)=\frac{f(M)}{[G:M]^2}.\]
Since $[G:M]$ divides $[G:L]$, the number $[G:M]^2$ divides $d$, and $[G:M]$ is $1$ or $p$. If it is $p$, then $f(M)=p^2/d$ is $1/q$ or $1/(qp)$. This is impossible because no squarefree number occurs (\cite[Theorem~1.2]{ta}, formalized in \cite{fp}). So $M=G$, $L=Z$, $d=[G:Z]$, and $m(G)=|G||Z|$. If $B$ is as in \eqref{eq:cd}, then its preimage $A$ is abelian, so $|A|^2\le|A||C_G(A)|\le|G||Z|$, that is, $|B|^2\le d$. For the last claim take $B=\langle u\rangle$.
\end{proof}

\begin{lemma}\label{lem:syl}
Let $|Q|=qp^k$ with $k\ge1$, and suppose that $Q$ has no element of order $pq$. Let $n_q$ be the number of Sylow $q$-subgroups and let $r\in Q$ have order $q$.
\begin{enumerate}
\item[(i)] $n_q=p^i$ with $0\le i\le k$ and $q\mid p^i-1$. If $n_q=1$, then $p^k\mid q-1$. If $n_q=p^k$, then $Q$ has a normal subgroup $N$ of order $p^k$.
\item[(ii)] If $S\le Q$ is a $p$-subgroup normalized by $r$, then $q$ divides $|S|-1$.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $R=\langle r\rangle$. The centralizer $C_Q(R)$ has no element of order $p$, so $C_Q(R)=R$. The first claim is Sylow's theorem. If $R$ is normal, then $Q/R$ embeds in $\mathrm{Aut}(R)$, so $p^k\mid q-1$. If $n_q=p^k$, then $N_Q(R)=R=C_Q(R)$, and Burnside's transfer theorem gives a normal complement $N$ of $R$. For (ii), $r$ acts on $S$ by conjugation. Its only fixed point is $1$, and all other orbits have length $q$.
\end{proof}

\section{Necessity}
\subsection*{Part (a)}
Let $d=qp^2$. Since $(pq)^2>qp^2$, there is no element of order $pq$, and $q\le p^2$ because $q^2\le qp^2$. In Lemma~\ref{lem:syl}, $n_q=1$ gives $p^2\le q-1$, a contradiction. So $q$ divides $p-1$ or $p^2-1$, hence $p^2-1$.

\subsection*{A lemma on planes}
\begin{lemma}\label{lem:plane}
Let $N$ be an abelian normal subgroup of $Q$ of order $p^3$ such that $|N\cap K_u|=p$ for all $1\ne u\in N$. Then every subgroup $U\le N$ of order $p^2$ is normal in $Q$.
\end{lemma}
\begin{proof}
For $1\ne u\in N$ we have $N\cap K_u=\langle u\rangle$, because $u\in N\cap K_u$ and $p$ is prime. So $N$ has exponent $p$, and $(u,v)\mapsto[u,v]$ is an alternating bimultiplicative map from $N$ to $Z$. Let $U=\langle u,v\rangle$. Then $c=[u,v]\ne1$, and for every $1\ne w\in U$ the set $\{[w,s]:s\in U\}$ is $\langle c\rangle$. Let $x\in Q$ and $U'=xUx^{-1}$. Since $|U||U'|>|N|$, there is $1\ne w\in U\cap U'$. The commutator of $xux^{-1}$ and $xvx^{-1}$ is also $c$. So there are $s\in U$ and $t\in U'$ with $[w,s]=c=[w,t]$. Then $[w,s^{-1}t]=1$, so $s^{-1}t\in\langle w\rangle$ and $t\in U$. Also $t\notin\langle w\rangle$ because $c\neq1$. Hence $U'=\langle w,t\rangle=U$.
\end{proof}

\subsection*{Part (b), \texorpdfstring{$q>p$}{q > p}}
Let $d=qp^3$ with $q>p$ and $(p,q)\ne(2,3)$. There is no element of order $pq$, since $(pq)^2>qp^3$, and $q\le p^3$. We use Lemma~\ref{lem:syl} with $k=3$. The case $n_q=1$ would give $p^3\le q-1$. The prime $q$ does not divide $p-1$. If $q\mid p^2-1$, then $q\mid p+1$, so $q=p+1$ and $(p,q)=(2,3)$, which we excluded. So $n_q=p^3$, there is a normal subgroup $N$ of order $p^3$, and $q<p^3$. Let $r$ have order $q$. By Lemma~\ref{lem:syl}(ii), a subgroup of $N$ that is normalized by $r$ is $1$ or $N$. In particular $Z(N)=N$.

The set $\{u\in N: N\le K_u\}$ is a subgroup normalized by $r$. If it is $N$, then \eqref{eq:cd} gives $p^6\le qp^3$, a contradiction. So it is trivial, and $|N\cap K_u|\in\{p,p^2\}$ for $1\ne u\in N$.

If $|N\cap K_u|=p$ for all $u\neq1$, then Lemma~\ref{lem:plane} gives a subgroup of order $p^2$ normalized by $r$, a contradiction. Otherwise let $E=N\cap K_u$ have order $p^2$. We claim that $[e,e']=1$ for all $e,e'\in E$. This is clear if $E=\langle u\rangle$. Otherwise $\langle u\rangle$ has order $p$, and for $e\in E\setminus\langle u\rangle$ the group $E\cap K_e$ contains $u$ and $e$, so it is $E$; for $e\in\langle u\rangle$ use $E\le K_u$. Hence $N\cap K_e=E$ for all $1\ne e\in E$. Now $E'=rEr^{-1}$ has the same property, and $E\cap E'$ contains some $e\ne1$. So $E'=N\cap K_e=E$ is normalized by $r$, a contradiction.

\subsection*{Part (b), \texorpdfstring{$q<p$}{q < p}}
Let $d=qp^3$ with $q<p$. By Sylow's theorem $Q$ has a normal subgroup $N$ of order $p^3$. If $B\le N$ is as in \eqref{eq:cd}, then $|B|^2\le qp^3<p^4$, so $|B|\le p$. Hence every $1\neq u\in N$ has order $p$, and $N\cap K_u=\langle u\rangle$, because $[\,\cdot\,,\cdot\,]$ is trivial on $\langle u,v\rangle$ for $v\in K_u$. Let $r\in Q$ have order $q$.

\emph{$r$ does not centralize $N$.} Otherwise, for every $u\in N$ the commutator $[r,u]$ is trivial modulo $Z$. So it lies in $Z$, and $[r,u]^q=[r^q,u]=1$ and $[r,u]^p=[r,u^p]=1$. So $[r,u]=1$, and $K_r$ contains $N$ and $r$. Thus $K_r=Q$ and $r=1$, a contradiction.

\emph{$N$ abelian.} By Lemma~\ref{lem:plane} the element $r$ normalizes every subgroup of order $p^2$ of $N\cong\F_p^3$, and hence every subgroup of order $p$, as an intersection of two of these. Take $1\neq u\in N$ and $v,w$ such that $N=\langle u,v,w\rangle$, and let $r$ act on $u,v,w$ as the powers $a,b,c$. Conjugation fixes $[u,v]$, $[v,w]$, and $[u,w]$, which have order $p$. So $ab\equiv bc\equiv ac\equiv1$ and $a^2\equiv a^2bc=(ab)(ac)\equiv1\pmod p$. So $r^2$ centralizes $N$. If $q$ were odd, then $r\in\langle r^2\rangle$ would centralize $N$. So $q=2$.

\emph{$N$ not abelian.} Let $1\ne z_0\in Z(N)$. Recall that $[z_0,x]$ is the commutator of lifts to $G$, so it need not be trivial for $x\in N$. The map $\psi:N\to Z$, $\psi(x)=[z_0,x]$, is a homomorphism with kernel $N\cap K_{z_0}=\langle z_0\rangle$. Its image is abelian, so the derived subgroup of $N$ lies in $\langle z_0\rangle$. Choose $h,k\in N$ whose commutator $z=hkh^{-1}k^{-1}$ in $N$ is nontrivial. Then $\langle z\rangle=\langle z_0\rangle$ is central in $N$ and contains all commutators of $N$. So $rzr^{-1}=z^m$ for some integer $m$, and $p\nmid m$. Let $ml\equiv1\pmod p$. For $x\in N$ and $x'=rxr^{-1}$ we have
\[[z,x]=[rzr^{-1},x']=[z^m,x']=[z,x'^m],\]
so $x'^m\in x\langle z\rangle$ and $x'\in x^l\langle z\rangle$. Taking commutators in $N$ of $h'\in h^l\langle z\rangle$ and $k'\in k^l\langle z\rangle$ gives $z^m=z^{l^2}$. So $m\equiv l^2$, and $m^3\equiv(ml)^2\equiv1$. Also $m^q\equiv1$, since $r^q=1$. If $m\equiv1$, then $l\equiv1$, and $rxr^{-1}=xz^{j}$ with $j=j(x)$. Then $x=r^qxr^{-q}=xz^{qj}$, so $z^j=1$, and $r$ centralizes $N$, a contradiction. So $m$ has order $3$ modulo $p$. Hence $3\mid q$, that is $q=3$, and $3\mid p-1$. \qed

\section{Existence}
\begin{lemma}\label{lem:E}
Let $G$ be a finite group, $H$ a normal subgroup of index $q$, and $Z\le H$ a central subgroup of $G$ with $[H:Z]=n$. Suppose that
\begin{enumerate}
\item[(i)] $|C_H(u)|\le p|Z|$ for all $u\in H\setminus Z$,
\item[(ii)] $C_G(g)\cap H\le Z$ for all $g\in G\setminus H$,
\end{enumerate}
and $p^2\le qn$, $q\le n$. Then $f(G)=1/(qn)$.
\end{lemma}
\begin{proof}
We have $m(G)\ge|G||Z(G)|\ge|G||Z|$. We show $|A||C_G(A)|\le|G||Z|=qn|Z|^2$ for every $A\le G$. This is clear if $A\le Z$ or $C_G(A)\le Z$. Otherwise choose $u\in A\setminus Z$ and $v\in C_G(A)\setminus Z$. If $A\le H$, then $C_G(A)\le H$, because an element $g\in C_G(A)\setminus H$ would give $u\in C_G(g)\cap H\le Z$. So $|A|\le|C_H(v)|\le p|Z|$ and $|C_G(A)|\le|C_H(u)|\le p|Z|$. The product is at most $p^2|Z|^2\le qn|Z|^2$. If $A\not\le H$, then $C_G(A)\cap H\le Z$ by (ii) for an element $g\in A\setminus H$. So $v\notin H$, and $A\cap H\le C_G(v)\cap H\le Z$ by (ii) for $v$. Hence $|A|\le q|Z|$ and $|C_G(A)|\le q|Z|$, and the product is at most $q^2|Z|^2\le qn|Z|^2$. So $m(G)=|G||Z|$ and $f(G)=|Z|/|G|=1/(qn)$.
\end{proof}

In each of the following cases $G=H\rtimes C$, where $C=\langle\zeta\rangle$ is a group of order $q$ in the multiplicative group of a finite field $\F$. The first coordinate of $H$ runs over a set $V$ of $n$ elements, and $Z=\{(0,s)\}$. The group $C$ acts trivially on $Z$. We list the product of $H$ and the action of $c\in C$.
\begin{enumerate}
\item[(a1)] $q\mid p-1$, $\F=\F_p$, $V=\F^2$, $n=p^2$: $(u,s)(v,t)=(u+v,\,s+t+u_1v_2)$, and $c\cdot(u,s)=(cu_1,c^{-1}u_2,s)$.
\item[(a2)] $q\mid p+1$, $\F=\F_{p^2}$, $V=\F$, $n=p^2$: $(u,s)(v,t)=(u+v,\,s+t+uv^p)$, and $c\cdot(u,s)=(cu,s)$.
\item[(b1)] $q=2$, $p$ odd, $\F=\F_p$, $V=\F^3$, $n=p^3$, $s\in\F^3$: $(u,s)(v,t)=(u+v,\,s+t+(u_2v_3,u_3v_1,u_1v_2))$, and $c\cdot(u,s)=(cu,s)$, $c=\pm1$.
\item[(b2)] $q=3$, $p\equiv1\pmod3$, $\F=\F_p$, $V=\F^2\times\F$, $n=p^3$, $s\in\F^2$: with $w\wedge w'=w_1w'_2-w_2w'_1$,
\begin{multline*}
(w,e,s)(w',e',s')=\bigl(w+w',\ e+e'+w\wedge w',\\ s+s'+3(ew'-e'w)+(w\wedge w')(w'-w)\bigr),
\end{multline*}
and $c\cdot(w,e,s)=(cw,c^2e,s)$.
\end{enumerate}
In (a1), (a2), and (b1) the product comes from a biadditive map that is invariant under $C$: in (a2) because $c^{p+1}=1$, and in (b1) because $c^2=1$. In (b2), associativity is a polynomial identity over $\mathbb Z$, and $C$ acts by automorphisms because $c^3=1$. This group $H$ is the relatively free group with two generators of class $3$ and exponent $p$, in coordinates from the Baker--Campbell--Hausdorff formula after a rescaling.

Condition (i): two elements of $H$ commute if and only if, respectively,
\[u_1v_2=v_1u_2;\qquad uv^p=vu^p;\qquad u\times v=0;\qquad (w,e)\times(w',e')=0,\]
where $\times$ is the cross product in $\F^3$; in (b2) we use $p\ne2,3$. For fixed $u\ne0$ this has at most $p$ solutions $v$: in (a2) it says $(v/u)^p=v/u$, and in the other cases $v$ is a multiple of $u$. So $|C_H(u)|\le p|Z|$.

Condition (ii): let $g=(h,c)$ with $c\ne1$ commute with $v\in H$. In (a1), (a2), and (b1), comparison of the first coordinates gives $c\cdot v=v$ modulo $Z$, and so $v\in Z$, because the action of $c\ne1$ on $V$ has no nonzero fixed point. In (b2) the $w$-coordinate of $v$ satisfies $cw=w$, so $w=0$. Then the $e$-coordinate satisfies $c^2e=e$, and $c^2\ne1$, so $e=0$.

It is easy to check that $p^2\le qn$ and $q\le n$ in all cases; in (a), $q\le p+1\le p^2$. Lemma~\ref{lem:E} gives $f(G)=1/(qp^2)$ in (a1) and (a2), and $f(G)=1/(qp^3)$ in (b1) and (b2). In part (b), the remaining case $q=3$, $p=2$ is $f(S_4)=1/24$, which is in \cite{ta}. This completes the proof of Theorem~\ref{thm:main}. \qed

\section{Formalization}
\begin{sloppypar}
Theorem~\ref{thm:main} is formalized in Lean~4 \cite{lean} with Mathlib \cite{mathlib}. The definition of the ratio, the identities in the proof of Lemma~\ref{lem:red}, the theorem on squarefree $d$, and $m(S_4)=24$ come from the formalization of \cite{ta} by Google DeepMind \cite{fp}, where the open problem is not treated. Our files are in the directory \path{chermak-delgado-ratio} of the repository
\end{sloppypar}
\begin{center}
\url{https://github.com/wray-lee/oeis-conjectures-lean}
\end{center}
\begin{sloppypar}\noindent
(commit \texttt{c6cc62a3bcf2e887da9edf7953ea6916f8e6d242}). The file \path{Proofs/Check/CdMain.lean} prints the axioms: only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. There is no \texttt{sorry}, \texttt{native\_decide}, or custom axiom. The main statements are as follows, with some symbols written in ASCII.
\end{sloppypar}
{\small
\begin{verbatim}
def Realizable (d : Nat) : Prop :=
  exists (G : Type) (_ : Group G) (_ : Finite G),
    chermakDelgadoRatio G = 1 / (d : Rat)

theorem realizable_sq (hp : p.Prime) (hq : q.Prime) (hpq : p != q) :
    Realizable (q * p ^ 2) <-> q | p ^ 2 - 1

theorem realizable_cube (hp : p.Prime) (hq : q.Prime) (hpq : p != q) :
    Realizable (q * p ^ 3) <-> q = 2 \/ q = 3 /\ (p = 2 \/ p % 3 = 1)
\end{verbatim}
}

\section*{Acknowledgments}
This note and the accompanying Lean formalization are primarily AI-generated (produced with Claude, Anthropic) under the direction of the responsible person, Yufeng Liu (Hokkaido University, ORCID \texttt{0009-0006-8032-7848}); no human author is claimed.

\end{document}